\documentclass[11pt]{article}
\usepackage[a4paper,margin=1.08in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xcolor}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtheorem*{remark}{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Wloc}{W^{2,p}_{\mathrm{loc}}}
\newcommand{\hU}{\widehat{\nabla U}}
\newcommand{\ha}{\widehat{\nabla\alpha}}
\newcommand{\hB}{\widehat{B}}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diver}{div}

\title{Rotating dust stars do not exist in regular circular spacetimes}
\author{Ian D'Ambrosio\\ Nth Research Collective}
\date{December 21, 2026}

\begin{document}
\maketitle

\begin{abstract}
\noindent
In 2010 Pfister asked whether isolated rotating dust stars can exist in general relativity. We prove nonexistence for stationary, axisymmetric, asymptotically flat spacetimes on $\R^4$ with a regular axis. We assume a global adapted Cartesian chart in which the metric is $W^{2,p}_{\mathrm{loc}}$, $p>3$. The planes orthogonal to the stationary and axial Killing fields must be tangent to the surfaces of constant time and azimuth. The axial orbits must be spacelike off the axis, so there are no closed azimuthal causal curves. In this class, dust of nonnegative density moving along the Killing orbits forces the spacetime to be Minkowski. The rotation law, shape and number of bodies are arbitrary. The density can jump across a surface, but we exclude surface layers.

In Weyl coordinates, hoop stress and frame dragging contribute with the same sign to a differential inequality for the conformal factor $\alpha$. This extends an inequality of Han, Khuri, Weinstein and Xiong for vacuum black holes. In a nonflat solution the inequality makes $\sqrt{-\alpha}/\rho$ positive and superharmonic on $\R^5$. On the axis, it equals $|\partial_z U|/\sqrt{2}$, where $e^U$ is the lapse. Thus $U$ has no critical point on the axis, but asymptotic flatness forces one. With the stated field and horizon hypotheses, the same argument forces charged dust to be static and extremal and excludes equilibrium of two nondegenerate black holes.
\end{abstract}

\section{Introduction and results}

\subsection{The question}

Dust is matter without pressure. Its particles fall freely, and its energy--momentum tensor is
\begin{equation}\label{eq:dust}
T_{ab}=\mu\,u_au_b,\qquad u^au_a=-1,\qquad \mu\ge 0 .
\end{equation}
A \emph{dust star} would be an isolated body of dust in equilibrium in its own gravitational field, held up by rotation alone. In Newtonian gravity there is none: the centrifugal force is horizontal, nothing balances the attraction along the axis, and the body would collapse to a disk. Proofs were given by Schaudt and Pfister~\cite{SP}. In general relativity the answer is not obvious. Rotating matter drags inertial frames along, the resulting gravitomagnetic force can be repulsive, and exact solutions with rotating dust do exist: van Stockum's infinite cylinder~\cite{vS}, Bonnor's cloud, whose centre is singular~\cite{Bo}, and the infinitely thin disk of Neugebauer and Meinel~\cite{NM}.

``Do rotating dust stars exist in general relativity?'' is the title of a paper by Pfister~\cite{Pf}. Its abstract describes a balance between gravitoelectric attraction and gravitomagnetic repulsion. For a broad class, it gives nonexistence conditional on ruling out minima of the gravitational potential in the exterior vacuum. Caporali~\cite{Cap} excludes asymptotically flat dust with density positive everywhere, as described by G\"urlebeck~\cite{Gu}. Frauendiener~\cite{Fr} treats spatially compact manifolds.

Earlier results also treat rigid rotation. Asymptotically flat, rigidly rotating dust of the van Stockum class must be singular~\cite{BJK}. G\"urlebeck~\cite{Gu} treats rigidly rotating bodies whose density vanishes at the surface. Zingg, Aste and Trautmann~\cite[Section~3.1.3]{ZAT} exclude bounded rigid dust clouds under conditions on the boundary and on regularity at the axis. Their integral argument uses a vanishing gradient of the dust potential on the matter boundary. Marvan~\cite{Mar} gives rigid dust--vacuum matches when a matching surface exists. Such a match alone does not give a globally regular, isolated body.

Locally, Winicour~\cite{Wi} reduced the equations for dust in circular motion to quadratures. The inputs are an axisymmetric solution of the flat Laplace equation and a function of one variable. The difficulty is global. We show that no circular rotation law gives a dust star in the class defined below. We assume a global adapted chart whose constant-time, constant-azimuth surfaces are orthogonal to the Killing orbits. We also exclude closed azimuthal causal curves by requiring $g(\eta,\eta)>0$ off the axis, where $\eta$ is the axial Killing field.

\subsection{The main theorem}

We use units with $G=c=1$ and signature $(-,+,+,+)$. On $\R^3$ with coordinates $(x,y,\zeta)$ let $r^2=x^2+y^2+\zeta^2$.

\begin{definition}\label{def:iso}
An \emph{isolated circular spacetime} is $M=\R\times\R^3$ with coordinates $(t,x,y,\zeta)$ and a Lorentzian metric $g$ such that the following holds.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
\item \emph{Symmetry and regularity.} The components $g_{ab}$ do not depend on $t$, $g$ is invariant under rotations about the axis $\{x=y=0\}$, and $g_{ab}\in\Wloc(\R^3)$ for some $p>3$. Let $\xi=\partial_t$ and $\eta=x\partial_y-y\partial_x$ be the Killing fields and $\varphi$ the polar angle in the $(x,y)$-plane. Off the axis, the planes orthogonal to $\xi$ and $\eta$ are tangent to the surfaces of constant $t$ and $\varphi$.
\item \emph{Causality.} $g(\eta,\eta)>0$ off the axis.
\item \emph{Asymptotic flatness.} $g_{ab}\to\mathrm{diag}(-1,1,1,1)$ and $r\,\partial_cg_{ab}\to0$ uniformly as $r\to\infty$.
\end{enumerate}
\end{definition}

By (a) the metric is $C^{1,1-3/p}_{\mathrm{loc}}$ in the given Cartesian chart. Its weak second derivatives and the density can jump, but we do not admit surface layers. Condition (a) assumes a global chart with the stated orthogonality, not just integrability of the orthogonal planes. Classical circularity theorems explain local integrability for smooth circular dust with a regular axis~\cite{Pap66,KT,Ca,Go}. We do not use them to deduce the global chart, or its $W^{2,p}_{\mathrm{loc}}$ metric regularity, from circular dust motion. We assume both in all three theorems (on the exterior domain in Definition~\ref{def:bh}). The proof below constructs Weyl coordinates from this chart.

Nondegeneracy of $g$ and the orthogonal splitting make the Gram matrix of $\xi,\eta$ nondegenerate off the axis. The class in Definition~\ref{def:iso} has no horizon rods. Ergoregions are allowed. Condition (b) rules out closed timelike or null azimuthal circles. We do not assume the stronger condition that there are no closed causal curves of any kind.

Vectors orthogonal to $\xi$ and $\eta$ are called \emph{meridional}. We say that $T$ has \emph{no meridional stress} if $T(Y,Y')=0$ for all meridional $Y,Y'$, and we call
\[
S:=T(\eta,\eta)/g(\eta,\eta)
\]
the \emph{hoop stress}. Dust in circular motion, $u=u^t(\xi+\Omega\eta)$ with $u^t>0$ and an arbitrary function $\Omega$, has no meridional stress, and $S=\mu\,g(u,\eta)^2/g(\eta,\eta)\ge0$. The same is true for several circular dust streams at the same place, for example counter-rotating ones, and for circular streams of massless particles.

\begin{theorem}\label{thm:main}
Let $(M,g)$ be an isolated circular spacetime with $G_{ab}=8\pi T_{ab}$ almost everywhere, where $T$ has no meridional stress and $S\ge0$. Then $(M,g)$ is Minkowski space. In particular, there are no rotating dust stars: if the source is dust \eqref{eq:dust} in circular motion, then $\mu=0$.
\end{theorem}

Nothing is assumed about the rotation law, about the shape, topology or number of the bodies, or about the strength of the field. The dust may extend to infinity as far as (c) permits. No equation of motion is needed beyond Einstein's equations.

\subsection{Idea of the proof}\label{ssec:idea}

In Weyl coordinates the metric is
\begin{equation}\label{eq:metric}
g=-e^{2U}\dd t^2+\rho^2e^{-2U}(\dd\varphi+w\,\dd t)^2+e^{2\alpha-2U}(\dd\rho^2+\dd z^2),
\end{equation}
where $e^U$ is the lapse and $w$ describes the dragging of frames. The function $\alpha$ must vanish on a regular axis; a nonzero value there is the conical singularity, or strut, that is known from superpositions of black holes. The proof has three steps.
\begin{enumerate}[label=(\roman*),leftmargin=2.4em]
\item The field equations imply $\Delta\alpha+|\nabla\alpha|/\rho\ge 2|B|^2+8\pi\kappa^2S\ge0$, where $\Delta$ is the flat Laplacian in the $(\rho,z)$-plane, $B=\frac{\rho}{2} e^{-2U}\nabla w$ and $\kappa=e^{\alpha-U}$. Frame dragging and hoop stress enter with the same sign. Neither can replace a strut.
\item It follows that $\alpha\le0$, and that $\cG=\sqrt{-\alpha}/\rho$ is a superharmonic function on flat $\R^5$, where $\rho$ is the distance from a line.
\item On that line $\cG=|\partial_zU|/\sqrt2$. A superharmonic function $\cG\ge0$ that vanishes at one point vanishes identically. So either the spacetime is flat or $U$ has no critical point on the axis. But $U\to0$ at both ends of the axis, and Rolle's theorem gives a critical point.
\end{enumerate}

\subsection{Charged dust and black holes}

A Maxwell field changes the picture, because electric repulsion can balance gravity. The argument then shows exactly when it does. Let $F$ be an invariant closed $2$-form with continuous components and first derivatives in $L^p_{\mathrm{loc}}$, with $F_{ab}=O(r^{-2})$, and let
\begin{equation}\label{eq:maxwell}
\nabla_bF^{ab}=4\pi\sigma u^a,\qquad
T_{ab}=\mu\,u_au_b+\frac1{4\pi}\Bigl(F_{ac}F_b{}^c-\tfrac14g_{ab}F_{cd}F^{cd}\Bigr),
\end{equation}
where $u=u^t(\xi+\Omega\eta)$ with $u^t>0$, $\mu\ge0$, and the charge density $\sigma\in L^p_{\mathrm{loc}}$ vanishes where $\mu=0$.

\begin{theorem}[Charged dust]\label{thm:charged}
Let $(M,g)$ be an isolated circular spacetime with $G_{ab}=8\pi T_{ab}$ and \eqref{eq:maxwell}. Then there are Cartesian coordinates on $\R^3$ and functions $V,\Phi$ with
\begin{equation}\label{eq:MP}
g=-V^{-2}\dd t^2+V^2(\dd x_1^2+\dd x_2^2+\dd x_3^2),\qquad \Delta_3V=-4\pi\mu V^3,\qquad F=\dd t\wedge\dd\Phi,
\end{equation}
where $\Delta_3$ is the Laplacian of $\R^3$, $V\to1$ at infinity and $|\nabla\Phi|=|\nabla(V^{-1})|$. The dust is at rest, and $|\sigma|=\mu$ almost everywhere. If the support of $\mu$ is bounded, then $\sigma=\mu$ or $\sigma=-\mu$ throughout, and $F=\mp\,\dd t\wedge\dd(V^{-1})$. If $\sigma=0$, then the spacetime is flat and $F=0$.
\end{theorem}

These are the static Majumdar--Papapetrou solutions~\cite{Maj,Pap47} with extremally charged dust as source. Conversely, every bounded axially symmetric $\nu\ge0$ of compact support gives one, with $V=1+\int\nu(x')|x-x'|^{-1}\dd x'$ and $\mu=\nu V^{-3}$. So charged dust can be in equilibrium, but it cannot rotate.

\begin{definition}\label{def:bh}
Let $K_1,\dots,K_n\subset\R^3$, $n\ge0$, be disjoint closed balls with centres on the axis. An \emph{isolated circular spacetime with $n$ nondegenerate horizons} is $M=\R\times(\R^3\setminus\bigcup K_i)$ with a metric that satisfies (a)--(c) on this set, such that the metric induced on $\{t=0\}$ extends to a $C^1$ Riemannian metric up to the spheres $\partial K_i$, and the lapse $N=(-g^{tt})^{-1/2}$ extends to a $C^1$ function with $N=0$ and $\dd N\ne0$ on $\partial K_i$.
\end{definition}

The spheres $\partial K_i$ are the bifurcation surfaces of the horizons. That a nondegenerate horizon of a stationary black hole can be completed by a bifurcation surface is a theorem of R\'acz and Wald~\cite{RW}, which does not use the field equations.

\begin{theorem}[Black holes and dust]\label{thm:bh}
Let $(M,g)$ be an isolated circular spacetime with $n$ nondegenerate horizons, with $G_{ab}=8\pi T_{ab}$ and with $T$ as in Theorem~\ref{thm:main} or as in Theorem~\ref{thm:charged}.
\begin{enumerate}[label=(\Alph*),leftmargin=2.4em]
\item Then $n\le1$. Two or more nondegenerate black holes on a common axis cannot be held in equilibrium by dust, charged or neutral.
\item If $n=1$ and the source is neutral dust \eqref{eq:dust} in circular motion, then the closed support of $\mu$ does not meet the axis.
\end{enumerate}
\end{theorem}

\subsection{Relation to earlier work, and what is not covered}

The differential inequality in step (i) was discovered by Han, Khuri, Weinstein and Xiong in their proof that several vacuum black holes on a common axis are never in equilibrium without struts~\cite[Lemma~4.1]{HKWX1}, and extended by them to electrovacuum~\cite{HKWX2}. Those papers do not treat matter. In vacuum, part (A) of Theorem~\ref{thm:bh} is their theorem; in electrovacuum they prove it under an analyticity assumption at the axis. Three things are new here. First, matter without meridional stress and with $S\ge0$, in particular dust, contributes to the inequality with the favourable sign. Second, such matter admits global Weyl coordinates already for metrics of class $W^{2,p}$ (Lemma~\ref{lem:weyl}). Third, Lemma~\ref{lem:five}, the passage to $\R^5$, gives both the maximum principle and the behaviour at the axis. In \cite{HKWX1,HKWX2} the axis is treated by expansions in homogeneous harmonic polynomials, or under the assumption that the solution is analytic there. Neither is available in a star whose density jumps.

For static bodies that are separated by a totally geodesic surface, Beig and Schoen~\cite{BS} proved nonexistence for general matter. For charged matter, De and Raychaudhuri~\cite{DR} showed that static charged dust obeys $|\sigma|=\mu$ under additional assumptions on the charge or on the boundary, and Basso and Zanchin~\cite{BZ} studied rotating charged fluids under functional relations between the potentials. Theorem~\ref{thm:charged} needs no such relation.

Our results do not cover dust with meridional circulation, whose stress tensor has meridional components; matter with pressure or with velocity dispersion in the meridional directions, such as a real galaxy; negative densities; spacetimes with closed azimuthal causal curves; surface layers, such as the disk of~\cite{NM}; and degenerate horizons. We return to these points in Section~\ref{sec:remarks}.

\section{Global Weyl coordinates}

Let $P=\{t=0,\ y=0\}$, with coordinates $(x,\zeta)$, let $h$ be the metric induced on $P$, and let $\mathfrak s(x,\zeta)=(-x,\zeta)$.

\begin{lemma}\label{lem:weyl}
Let $(M,g)$ be an isolated circular spacetime and let the meridional trace of its Einstein tensor vanish almost everywhere, $h^{ij}G_{ij}=0$. Then there are functions $\rho,z$ that map the half-plane $\{x\ge0\}$ of $P$ homeomorphically onto $\{\rho\ge0\}$, and the axis onto $\{\rho=0\}$, such that $g$ has the form \eqref{eq:metric} off the axis. Moreover:
\begin{enumerate}[label=(\roman*),leftmargin=2.4em]
\item $U,w,\alpha\in\Wloc(\{\rho>0\})$;
\item $U$ is $C^1$ and $\alpha$ is continuous up to the axis; there $U_\rho=0$ and $\alpha=0$; and $\rho\nabla w\to0$ as $\rho\to0$, locally uniformly in $z$;
\item $U\to0$ and $\alpha\to0$ as $\rho^2+z^2\to\infty$, and $z\to\pm\infty$ at the two ends of the axis.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The orbit part.} Off the axis the tangent space is the orthogonal sum of $\mathrm{span}\{\xi,\eta\}$ and the meridional plane. As $g$ is nondegenerate, so is its restriction to $\mathrm{span}\{\xi,\eta\}$. Hence $W^2:=g(\xi,\eta)^2-g(\xi,\xi)g(\eta,\eta)$ has no zero off the axis. It is positive for large $r$, by (c), and therefore everywhere off the axis. Put
\[
X=g(\eta,\eta)>0,\qquad N=W/\sqrt X>0,\qquad w=g(\xi,\eta)/X .
\]
Then $g=-N^2\dd t^2+X(\dd\varphi+w\,\dd t)^2+h$, $N^{-2}=-g^{tt}$, and $h$ is positive definite off the axis.

\emph{The axis.} At a point of the axis the rotations fix $\partial_t,\partial_\zeta$ and turn $\partial_x,\partial_y$. Hence $g$ is there the orthogonal sum of its restriction to $\mathrm{span}\{\partial_t,\partial_\zeta\}$ and a multiple $c_0(\dd x^2+\dd y^2)$, and $c_0>0$ because $g$ has only one negative direction. By continuity $\partial_t\perp\partial_\zeta$ on the axis. So $g(\partial_t,\partial_t)$ and $g(\partial_\zeta,\partial_\zeta)$ have opposite signs all along the axis, and by (c) the first is negative and the second positive.

\emph{The plane $P$.} The rotation by $\pi$ restricts to $\mathfrak s$ on $P$, so $\mathfrak s$ is an isometry of $h$. By what we have shown and by (c), $h$ is positive definite on $P$ and tends to the Euclidean metric at infinity. So $h$ is uniformly equivalent to $\dd x^2+\dd\zeta^2$. With $\lambda=1-3/p$ we have $g_{ab}\in C^{1,\lambda}_{\mathrm{loc}}$, by Sobolev's embedding, and $h\in\Wloc$ off the axis. On $P$ we have $\eta=x\partial_y$, hence $X=x^2g_{yy}$ and $g(\xi,\eta)=x\,g_{ty}$. The function
\begin{equation}\label{eq:What}
\widehat W:=x\,N\sqrt{g_{yy}},\qquad N=(-g^{tt})^{-1/2},
\end{equation}
is of class $C^{1,\lambda}_{\mathrm{loc}}$ on $P$ and odd under $\mathfrak s$. It equals $W$ for $x\ge0$, and $\partial_x\widehat W=N\sqrt{g_{yy}}>0$ on the axis.

\emph{$W$ is harmonic.} For every metric of the form $-N^2\dd t^2+X(\dd\varphi+w\,\dd t)^2+h$ one has
\begin{equation}\label{eq:Wharm}
h^{ij}G_{ij}=W^{-1}\Delta_hW,\qquad W=N\sqrt X ;
\end{equation}
see the proof of Lemma~\ref{lem:ids}. Therefore $\Delta_hW=0$ for $x>0$.

\emph{A global conformal map.} Identify $(x,\zeta)$ with $x+i\zeta$. By the measurable Riemann mapping theorem~\cite{AB} there is exactly one quasiconformal homeomorphism $f$ of the plane that is conformal from $h$ to the Euclidean metric and satisfies $f(0)=0$, $f(i)=i$, $f(\infty)=\infty$. The map $-\overline{f\circ\mathfrak s}$ has the same properties, so it equals $f$. Hence $f$ maps the axis onto the imaginary axis, preserving its orientation, and $\{x>0\}$ onto $\{\re\omega>0\}$. Since $h$ is H\"older continuous, there are isothermal $C^1$ coordinates near every point~\cite{Ch} (see also~\cite{Pr}). In them $f$ is holomorphic and injective, so $f$ is a $C^1$ diffeomorphism. Its components are $h$-harmonic, and elliptic regularity gives $f\in C^{2,\lambda}_{\mathrm{loc}}(P)$, and $f\in W^{3,p}_{\mathrm{loc}}$ off the axis.

\emph{Identification of $W$.} The function $v=W\circ f^{-1}$ is harmonic and positive for $\re\omega>0$, and continuous with $v=0$ for $\re\omega=0$. We claim that $v=c\re\omega$ with a constant $c>0$. Extend $v$ to $\C$ as an odd function under $\omega\mapsto-\bar\omega$. By the reflection principle the extension is harmonic, so in polar coordinates $\omega=se^{i\theta}$
\[
v=\sum_{k\ge1}s^k(a_k\cos k\theta+b_k\sin k\theta),\qquad a_k=0\ (k\text{ even}),\quad b_k=0\ (k\text{ odd}).
\]
For $|\theta|\le\pi/2$ we have $|\cos k\theta|\le k\cos\theta$ if $k$ is odd and $|\sin k\theta|\le k\cos\theta$ if $k$ is even. Since $v\ge0$ for $|\theta|\le\pi/2$, the Fourier coefficients satisfy
\[
s^k|a_k|,\ s^k|b_k|\ \le\ \frac{2k}{\pi}\int_{-\pi/2}^{\pi/2}v(s,\theta)\cos\theta\,\dd\theta\ =\ k\,a_1s .
\]
Letting $s\to\infty$ we find $a_k=b_k=0$ for $k\ge2$, which proves the claim.

\emph{Weyl coordinates.} Put $\rho+iz:=c f$. Then $\rho=W$ for $x\ge0$ and $h=\kappa^2(\dd\rho^2+\dd z^2)$ with $\kappa^{-1}=|\dd W|_h$. With $U:=\ln N$ and $\alpha:=U+\ln\kappa$ we have $X=W^2/N^2=\rho^2e^{-2U}$, and $g$ takes the form \eqref{eq:metric}. Also
\begin{equation}\label{eq:alphaW}
e^{\alpha}=N/|\dd W|_h .
\end{equation}

\emph{Proof of} (i)--(iii). Statement (i) follows from the regularity of $g$ and $f$. For (ii), $U$ is $C^1$ on $P$ and even under $\mathfrak s$, while $\rho$ is odd and $z$ is even; so $U_\rho=0$ on the axis. On the axis $h_{x\zeta}=0$ and $h_{xx}=g_{xx}=g_{yy}$. So $|\dd\widehat W|_h=N$ there, and $\alpha=0$ by \eqref{eq:alphaW}. The component $g_{ty}$ is $C^{1,\lambda}$ and odd under $\mathfrak s$. Hence $g_{ty}/x$ is bounded near the axis, locally uniformly in $\zeta$, and its gradient is $O(|x|^{\lambda-1})$. The same holds for $w=(g_{ty}/x)/g_{yy}$, and thus $\rho\nabla w=O(\rho^\lambda)$. For (iii), (c) gives $N\to1$ and $\dd\widehat W=N\sqrt{g_{yy}}\,\dd x+x\,\dd(N\sqrt{g_{yy}})\to\dd x$. So $U\to0$ and, by \eqref{eq:alphaW}, $\alpha\to0$. Finally $f(\infty)=\infty$, and $f$ preserves the orientation of the axis.
\end{proof}

\section{The field equations}

From now on $\nabla$ and $\Delta$ are the flat gradient and Laplacian in the half-plane $\{\rho>0\}$, and $\Delta_3=\Delta+\rho^{-1}\partial_\rho$ is the Laplacian of $\R^3$ on functions of $(\rho,z)$. Let $\kappa=e^{\alpha-U}$ and
\[
B:=\tfrac12\rho\,e^{-2U}\nabla w,\qquad e_0=e^{-U}(\partial_t-w\,\partial_\varphi),\qquad e_3=\rho^{-1}e^{U}\partial_\varphi .
\]
The vectors $e_0,e_3$ are orthonormal, $\cE:=T(e_0,e_0)$ is the energy density seen by $e_0$, and $S=T(e_3,e_3)$. For a vector $v=(v_\rho,v_z)$ we write $\widehat v:=v_\rho-iv_z$, so that $|\widehat v|=|v|$.

\begin{lemma}\label{lem:ids}
For arbitrary $U,w,\alpha\in\Wloc(\{\rho>0\})$ the Einstein tensor of \eqref{eq:metric} satisfies $G_{\rho\rho}+G_{zz}=0$ and
\begin{align}
\tfrac12(G_{\rho\rho}-G_{zz})&=\rho^{-1}\alpha_\rho-(U_\rho^2-U_z^2-B_\rho^2+B_z^2),\label{eq:G1}\\
G_{\rho z}&=\rho^{-1}\alpha_z-2(U_\rho U_z-B_\rho B_z),\label{eq:G2}\\
\kappa^2G(e_3,e_3)&=\Delta\alpha+|\nabla U|^2-3|B|^2,\label{eq:G3}\\
\tfrac12\kappa^2\bigl[G(e_0,e_0)+G(e_3,e_3)\bigr]&=\Delta_3U-2|B|^2.\label{eq:G4}
\end{align}
\end{lemma}

\begin{proof}
These identities are classical; \eqref{eq:G3} is equation (3.17) of~\cite{Go}. The accompanying script verifies them symbolically from the full Einstein tensor. Here is a short derivation. Let $\gamma$ be the Gram matrix of $\xi,\eta$, so that $\det\gamma=-W^2$. The Ricci tensor of $\gamma_{AB}\,\dd x^A\dd x^B+h$ satisfies
\begin{equation}\label{eq:ricci}
R_{ij}=K_hh_{ij}-\nabla^h_i\nabla^h_j\ln W-\tfrac14\tr\bigl(\gamma^{-1}\partial_i\gamma\,\gamma^{-1}\partial_j\gamma\bigr),\qquad \gamma^{AB}R_{AB}=-W^{-1}\Delta_hW ,
\end{equation}
where $K_h$ is the Gauss curvature. As $h^{ij}G_{ij}=h^{ij}R_{ij}-R=-\gamma^{AB}R_{AB}$, this gives \eqref{eq:Wharm}, and $G_{\rho\rho}+G_{zz}=0$ if $W=\rho$. Let $\partial:=\partial_\rho-i\partial_z$. For \eqref{eq:metric} one finds
\[
\tfrac14\tr\bigl(\gamma^{-1}\partial\gamma\,\gamma^{-1}\partial\gamma\bigr)=\rho^{-2}-2\rho^{-1}\partial U+2(\partial U)^2-2\widehat B^2,
\quad
(\nabla^h\nabla^h\ln\rho)(\partial,\partial)=-\rho^{-2}-2\rho^{-1}\partial\ln\kappa .
\]
Hence $\frac12(G_{\rho\rho}-G_{zz})-iG_{\rho z}=\frac12R(\partial,\partial)=\rho^{-1}\partial\alpha-(\partial U)^2+\widehat B^2$, which is \eqref{eq:G1} and \eqref{eq:G2}. For the other two identities consider the slices of constant $t$. Their metric $e^{-2U}\bigl(e^{2\alpha}(\dd\rho^2+\dd z^2)+\rho^2\dd\varphi^2\bigr)$ has scalar curvature $\kappa^{-2}(-2\Delta\alpha+4\Delta_3U-2|\nabla U|^2)$, and their second fundamental form $\mathcal K$ satisfies $\tr\mathcal K=0$ and $|\mathcal K|^2=2\kappa^{-2}|B|^2$. The Laplacian of the lapse $N=e^U$ on the slice is $\kappa^{-2}N\Delta_3U$, and it equals $N\bigl(|\mathcal K|^2+\mathrm{Ric}(e_0,e_0)\bigr)$ with $\mathrm{Ric}(e_0,e_0)=\frac12[G(e_0,e_0)+G(e_3,e_3)]$. This is \eqref{eq:G4}. The Hamiltonian constraint, scalar curvature minus $|\mathcal K|^2$ equal to $2G(e_0,e_0)$, together with \eqref{eq:G4} gives \eqref{eq:G3}.
\end{proof}

\begin{proposition}\label{prop:ineq}
Let $G_{ab}=8\pi T_{ab}$, where $T$ has no meridional stress. Then almost everywhere on $\{\rho>0\}$
\begin{align}
\rho^{-1}\ha&=\hU^{\,2}-\hB^2,\label{eq:quad}\\
\Delta\alpha&=-|\nabla U|^2+3|B|^2+8\pi\kappa^2S,\label{eq:lap}\\
\Delta\alpha+\rho^{-1}|\nabla\alpha|&\ge2|B|^2+8\pi\kappa^2S.\label{eq:ineq}
\end{align}
\end{proposition}

\begin{proof}
\eqref{eq:quad} is \eqref{eq:G1} minus $i$ times \eqref{eq:G2}, and \eqref{eq:lap} is \eqref{eq:G3}. By \eqref{eq:quad}, $\rho^{-1}|\nabla\alpha|\ge|\nabla U|^2-|B|^2$. Add \eqref{eq:lap}.
\end{proof}

In vacuum, \eqref{eq:ineq} is Lemma~4.1 of~\cite{HKWX1}. Frame dragging appears in \eqref{eq:lap} with the factor $3$ and costs at most the factor $1$ in \eqref{eq:quad}. This surplus is the reason why gravitomagnetic repulsion never suffices. The hoop stress that the rotation needs only adds to it.

\section{A superharmonic function on five-dimensional space}

Write points of $\R^5=\R^4\times\R$ as $(q,z)$ and let $\rho=|q|$. On functions of $(\rho,z)$ the Laplacian of $\R^5$ is $\Delta_5=\Delta+3\rho^{-1}\partial_\rho$. A continuous function is called superharmonic if its distributional Laplacian is a non-positive measure; at every point it is then at least its average over small balls around that point.

\begin{lemma}\label{lem:five}
Let $D\subset\{\rho>0\}$ be open and connected, and let $A\in\Wloc(D)$, $p>2$, satisfy $A\ge0$ and
\begin{equation}\label{eq:Aineq}
\Delta A\le\rho^{-1}|\nabla A|\qquad\text{almost everywhere in }D.
\end{equation}
Then $\cG:=\sqrt A/\rho$ is superharmonic on $D_5=\{(q,z)\in\R^5:(|q|,z)\in D\}$. In particular, either $A\equiv0$ or $A>0$ in $D$.
\end{lemma}

\begin{proof}
For $\varepsilon>0$ let $A_\varepsilon=A+\varepsilon$ and $\cG_\varepsilon=\sqrt{A_\varepsilon}/\rho$. A direct computation gives
\begin{equation}\label{eq:G5}
2\rho^2\,\cG_\varepsilon\,\Delta_5\cG_\varepsilon=\Delta A+\frac{A_\rho}{\rho}-\frac{|\nabla A|^2}{2A_\varepsilon}-\frac{2A_\varepsilon}{\rho^2}.
\end{equation}
By \eqref{eq:Aineq} the first two terms together are at most $2|\nabla A|/\rho$. By the inequality between arithmetic and geometric means the last two together are at most $-2|\nabla A|/\rho$. So $\Delta_5\cG_\varepsilon\le0$ almost everywhere. As $\cG_\varepsilon\in\Wloc$, this holds in the sense of distributions, and it persists in the limit $\varepsilon\to0$, because $\cG_\varepsilon\to\cG$ locally uniformly. If $A$ vanishes somewhere, then the superharmonic function $\cG\ge0$ vanishes at a point of $D_5$ and, by the mean value property, on a ball around it. So the zero set of $\cG$ is open and closed in the connected set $D_5$.
\end{proof}

\begin{remark}
The dimension is forced. With $\Delta+k\rho^{-1}\partial_\rho$ in place of $\Delta_5$ the last term of \eqref{eq:G5} becomes $-2(k-2)A_\varepsilon/\rho^2$, so $k\ge2$ is needed. The same estimate, with $s=\rho|\nabla A|/A$, then requires $(k-1)s-\frac12s^2-2(k-2)\le0$ for all $s>0$. The maximum of the left side is $\frac12(k-3)^2$, so only $k=3$ works.
\end{remark}

\section{Proof of Theorem \ref{thm:main}}\label{sec:proof}

Since $T$ has no meridional stress, $h^{ij}G_{ij}=0$, and Lemma~\ref{lem:weyl} and Proposition~\ref{prop:ineq} apply. As $S\ge0$, \eqref{eq:ineq} says that for every constant $m$ the function $A=m-\alpha$ satisfies \eqref{eq:Aineq} on $\{\rho>0\}$.

\emph{Step 1: $\alpha\le0$.} By Lemma~\ref{lem:weyl}, $\alpha$ is continuous on $\{\rho\ge0\}$, vanishes for $\rho=0$ and tends to $0$ at infinity. Suppose $m:=\sup\alpha>0$. Then $m$ is attained at a point with $\rho>0$. By Lemma~\ref{lem:five}, applied to $A=m-\alpha\ge0$, we get $\alpha\equiv m$, a contradiction.

\emph{Step 2: a dichotomy.} Now apply Lemma~\ref{lem:five} to $A=-\alpha\ge0$. Either $\alpha\equiv0$ or $\alpha<0$ for all $\rho>0$.

If $\alpha\equiv0$, then \eqref{eq:ineq} gives $B=0$ and $S=0$, and \eqref{eq:lap} gives $\nabla U=0$. So $U\equiv0$ by Lemma~\ref{lem:weyl}(iii), and $w$ is constant. Since $g_{ty}=x\,g_{yy}w\to0$ at infinity, $w=0$. Then \eqref{eq:metric} is the Minkowski metric, $T=0$, and for dust $\mu=0$. This is the assertion.

\emph{Step 3: $\alpha<0$ is impossible.} Suppose $A=-\alpha>0$ for $\rho>0$. By Lemma~\ref{lem:weyl}(ii) we have $U_\rho\to0$ and $B\to0$ at the axis, so \eqref{eq:quad} gives
\[
\rho^{-1}\alpha_\rho=U_\rho^2-U_z^2-B_\rho^2+B_z^2\ \longrightarrow\ -U_z(0,z)^2\qquad(\rho\to0),
\]
locally uniformly in $z$. As $\alpha(0,z)=0$, integration yields $A/\rho^2\to\frac12U_z(0,z)^2$ locally uniformly. Hence $\cG=\sqrt A/\rho$ extends to a continuous function on $\R^5$ with
\begin{equation}\label{eq:axis}
\cG(0,z)=\tfrac1{\sqrt2}\,|U_z(0,z)| .
\end{equation}
By Lemma~\ref{lem:five}, $\cG$ is superharmonic away from the line $q=0$. It is superharmonic across this line as well. To see this, let $\phi\ge0$ be a test function on $\R^5$ and let $\chi_\varepsilon(q)=\chi(|q|/\varepsilon)$ with a smooth function $0\le\chi\le1$ that vanishes on $[0,1]$ and equals $1$ on $[2,\infty)$. Then
\[
0\ \ge\int\cG\,\Delta_5(\chi_\varepsilon\phi)=\int\cG\,\chi_\varepsilon\,\Delta_5\phi+O(\varepsilon^{-2})\cdot\mathrm{vol}\bigl(\{|q|\le2\varepsilon\}\cap\mathrm{supp}\,\phi\bigr)\ \longrightarrow\int\cG\,\Delta_5\phi ,
\]
since $\cG$ is locally bounded and the volume is $O(\varepsilon^4)$. Thus $\cG\ge0$ is superharmonic on $\R^5$ and positive for $q\ne0$. By the mean value property it is positive on the line $q=0$ too. By \eqref{eq:axis}, $U_z(0,z)\ne0$ for every $z$. But $U(0,\cdot)$ is a $C^1$ function on $\R$ that tends to $0$ at both ends, by Lemma~\ref{lem:weyl}(iii), so $U_z(0,z)=0$ for some $z$. This contradiction proves the theorem.\hfill$\qed$

\section{Charged dust: proof of Theorem \ref{thm:charged}}\label{sec:charged}

\emph{The field is circular.} Since $F$ and the metric are invariant and $J=\sigma u$ is a combination of $\xi$ and $\eta$, Maxwell's equations give $\dd\bigl(F(\xi,\eta)\bigr)=0$ and $\dd\bigl((\star F)(\xi,\eta)\bigr)=0$. Both functions vanish on the axis, where $\eta=0$, and hence everywhere. With $e_1=\kappa^{-1}\partial_\rho$, $e_2=\kappa^{-1}\partial_z$ the only components of $F$ are therefore
\[
E_i=F(e_i,e_0),\qquad H_i=F(e_i,e_3)\qquad(i=1,2),
\]
and, writing $\widehat E=E_1-iE_2$ and $\widehat H=H_1-iH_2$, the electromagnetic part $T^{\mathrm{em}}$ of $T$ satisfies
\begin{equation}\label{eq:em}
\begin{gathered}
T^{\mathrm{em}}_{11}+T^{\mathrm{em}}_{22}=0,\qquad 8\pi T^{\mathrm{em}}(e_0,e_0)=8\pi T^{\mathrm{em}}(e_3,e_3)=|E|^2+|H|^2,\\
4\pi\bigl(T^{\mathrm{em}}_{11}-T^{\mathrm{em}}_{22}-2iT^{\mathrm{em}}_{12}\bigr)=\widehat H^2-\widehat E^2 .
\end{gathered}
\end{equation}

\emph{The inequality.} The meridional trace of $T$ vanishes, so Lemma~\ref{lem:weyl} applies. By Lemma~\ref{lem:ids},
\begin{align}
\rho^{-1}\ha&=\hU^{\,2}-\hB^2+\kappa^2(\widehat H^2-\widehat E^2),\label{eq:quadem}\\
\Delta\alpha&=-|\nabla U|^2+3|B|^2+\kappa^2(|E|^2+|H|^2)+8\pi\kappa^2S_{\mathrm d},\label{eq:lapem}
\end{align}
where $S_{\mathrm d}=\mu\,g(u,e_3)^2\ge0$ is the hoop stress of the dust. The electromagnetic terms cancel in the estimate, and
\begin{equation}\label{eq:ineqem}
\Delta\alpha+\rho^{-1}|\nabla\alpha|\ \ge\ 2|B|^2+8\pi\kappa^2S_{\mathrm d}\ \ge\ 0 .
\end{equation}
So Steps 1 and 2 of Section~\ref{sec:proof} apply: either $\alpha\equiv0$ or $\alpha<0$ for $\rho>0$.

\emph{Proof that $\alpha\equiv0$.} At a point of the axis $F$ is invariant under rotations, so it is a combination of $\dd t\wedge\dd\zeta$ and $\dd x\wedge\dd y$. Hence $E_1\to0$ and $H_2\to0$ at the axis, while $E_2$ and $H_1$ have limits. Since $\kappa=e^{-U}$ on the axis, \eqref{eq:quadem} gives, as in Step 3,
\begin{equation}\label{eq:axisem}
\frac{-\alpha}{\rho^2}\ \longrightarrow\ \cG(0,z)^2=\tfrac12\Bigl[U_z^2-e^{-2U}(E_2^2+H_1^2)\Bigr](0,z)
\end{equation}
locally uniformly. If $\alpha<0$ for $\rho>0$, then $\cG>0$ on the axis as before. But at a zero of $U_z(0,\cdot)$, which exists by Rolle's theorem, the right side of \eqref{eq:axisem} is not positive. Hence $\alpha\equiv0$.

\emph{The metric.} By \eqref{eq:ineqem}, $B=0$ and $S_{\mathrm d}=0$. So $w=0$ as before, and $u=e_0=e^{-U}\xi$ wherever $\mu>0$: the dust is at rest. Put $V=e^{-U}=\kappa$. Then \eqref{eq:metric} is the metric in \eqref{eq:MP}, with $x_1+ix_2=\rho e^{i\varphi}$ and $x_3=z$. Equation \eqref{eq:lapem} becomes $|\nabla U|^2=V^2(|E|^2+|H|^2)$, and \eqref{eq:G4} becomes $\Delta_3U=4\pi V^2\mu+V^2(|E|^2+|H|^2)$. Therefore
\[
\Delta_3V=V\bigl(|\nabla U|^2-\Delta_3U\bigr)=-4\pi\mu V^3 .
\]
This holds on $\R^3$ in the sense of distributions, because $\nabla V$ is bounded near the axis; and $V\in\Wloc(\R^3)$.

\emph{The potentials.} Since $J$ is parallel to $\xi$, the $1$-forms $F(\xi,\cdot)$ and $(\star F)(\xi,\cdot)$ are closed. Write them as $\dd\Phi$ and $\dd\Psi$. As $F=O(r^{-2})$, we may choose $\Phi,\Psi\to0$ at infinity. We have $E=-\nabla\Phi$, and $\widehat H^2=-(\widehat{\nabla\Psi})^2$. Maxwell's equations read
\[
\diver(V^2\nabla\Phi)=-4\pi\sigma V^3,\qquad \diver(V^2\nabla\Psi)=0\qquad\text{on }\R^3 .
\]
By the maximum principle $\Psi=0$, so $H=0$ and $F=\dd t\wedge\dd\Phi$. Now \eqref{eq:quadem} says $\hU^{\,2}=V^2\widehat E^2$, that is, $\nabla U=\pm V\nabla\Phi$ at every point. Hence $|\nabla\Phi|=|\nabla(V^{-1})|$. On the open set $\mathcal O=\{\nabla V\ne0\}$ we have $\nabla\Phi=\epsilon\,\nabla(V^{-1})$, with a sign $\epsilon=\pm1$ that is continuous and thus locally constant.

\emph{The charge.} On $\mathcal O$ the two equations for $V$ and $\Phi$ give $-4\pi\sigma V^3=\diver(V^2\nabla\Phi)=-\epsilon\Delta_3V=4\pi\epsilon\mu V^3$, so $\sigma=-\epsilon\mu$. On the complement of $\mathcal O$ the second derivatives of $V$ vanish almost everywhere, so $\mu=0$, and $\sigma=0$ by assumption. Hence $|\sigma|=\mu$ almost everywhere. If $\sigma=0$, then $\mu=0$, $V$ is harmonic and tends to $1$, so $V\equiv1$, $\nabla\Phi=0$, and the spacetime is flat with $F=0$.

\emph{The sign.} Let the support of $\mu$ be bounded and $\mu\not\equiv0$. Then $V=1+\int\mu V^3|x-x'|^{-1}\dd x'$, so $\nabla V\ne0$ outside a large ball, and exactly one component of $\mathcal O$ is unbounded. We show that there is no bounded component $\mathcal O'$. The functions $\partial_iV$ are continuous, belong to $W^{1,p}_{\mathrm{loc}}$ and vanish on $\partial\mathcal O'$. So $1_{\mathcal O'}\partial_iV$ belongs to $W^{1,p}(\R^3)$, has compact support, and has the derivatives $1_{\mathcal O'}\partial_j\partial_iV$. Therefore $\int_{\mathcal O'}\Delta_3V=0$, and $\mu=0$ on $\mathcal O'$. Then $\partial_iV$ is harmonic in $\mathcal O'$ with zero boundary values, so $\nabla V=0$ in $\mathcal O'$, a contradiction. Thus $\mathcal O$ is connected, $\epsilon$ is constant, $\sigma=-\epsilon\mu$, and $\nabla\Phi=\epsilon\nabla(V^{-1})$ everywhere, since both sides vanish off $\mathcal O$.\hfill$\qed$

\section{Black holes: proof of Theorem \ref{thm:bh}}

For $n=0$ statement (A) is trivial. Let $n\ge1$.

\emph{Coordinates.} Let $Q$ be the closure of $\{x>0\}\setminus\bigcup K_i$ in $P$. Its boundary consists of $n+1$ intervals of the axis and $n$ half-circles, and together with $\infty$ it is a Jordan curve. Define $X,N,w,W$ as in Section~2. Then $W>0$ inside $Q$ and $W=0$ on $\partial Q$. On every interval of the axis $g(\partial_\zeta,\partial_\zeta)>0$, because the metric induced on $\{t=0\}$ is Riemannian; so $g(\partial_t,\partial_t)<0$ there, and $N>0$. Extend $h$ from $Q\cup\mathfrak s(Q)$ to the plane by the Euclidean metric on the sets $K_i\cap P$, and let $f$ be the normalized quasiconformal map of Lemma~\ref{lem:weyl}. It maps the interior of $Q$ conformally onto a domain in $\{\re\omega>0\}$ that is bounded by the Jordan curve $f(\partial Q)\cup\{\infty\}$. By the theorems of Riemann and Carath\'eodory there is a biholomorphic map $\psi$ of this domain onto $\{\re\omega>0\}$ that extends to a homeomorphism of the closures with $\psi(\infty)=\infty$. As in Lemma~\ref{lem:weyl}, $W\circ(\psi\circ f)^{-1}=c\re\omega$. We put $\rho+iz:=c\,\psi\circ f$ and obtain \eqref{eq:metric} with Lemma~\ref{lem:weyl}(i). The line $\{\rho=0\}$ is now divided into $n$ closed intervals that represent the horizons and $n+1$ open intervals, the \emph{axis rods}, that represent the axis. If $n\ge2$, some axis rod is bounded, and its two endpoints are poles of horizons.

Near an open axis rod the function $\widehat W$ of \eqref{eq:What} is $C^1$, odd, and $h$-harmonic off the axis; hence it is weakly $h$-harmonic across the axis. Moreover $\dd\widehat W\ne0$ there, and $\dd z=\star_h\dd\widehat W$. So $(\rho,z)$ are regular coordinates near each axis rod, and Lemma~\ref{lem:weyl}(ii) holds there. Lemma~\ref{lem:weyl}(iii) holds at infinity.

\emph{Behaviour of $\alpha$ at the horizons.} Let $Y=\sqrt X$, so $W=NY$. By \eqref{eq:alphaW},
\begin{equation}\label{eq:pole}
e^{-2\alpha}=|\dd Y|_h^2+2\,\frac YN\,\langle\dd N,\dd Y\rangle_h+\Bigl(\frac YN\Bigr)^2|\dd N|_h^2 .
\end{equation}
At a point of $\partial K_i$ off the axis we have $Y>0$, $N\to0$ and $\dd N\ne0$, so $\alpha\to-\infty$. At a pole of $\partial K_i$, that is, where $\partial K_i$ meets the axis, $Y=x\sqrt{g_{yy}}$ and $h_{x\zeta}=0$, $h_{xx}=g_{yy}$, $\partial_xN=0$. So $|\dd Y|_h\to1$, $\langle\dd N,\dd Y\rangle_h\to0$ and $|\dd N|_h\to k$ for some $k>0$. Given $0<\delta<k^2/2$, the right side of \eqref{eq:pole} is near the pole at least
\[
1-\delta-2\delta\tau+\tfrac12k^2\tau^2\ \ge\ 1-\delta-2\delta^2/k^2,\qquad\tau=Y/N\ge0 .
\]
So $\limsup\alpha\le0$ at the poles. On the axis rods and at infinity $\alpha\to0$.

\emph{Positivity on the axis rods.} Inequality \eqref{eq:ineq} or \eqref{eq:ineqem} holds for $\rho>0$, and $\limsup\alpha\le0$ everywhere on $\{\rho=0\}$ and at infinity. As in Step 1 of Section~\ref{sec:proof}, $\alpha\le0$. As in Step 2, $\alpha<0$ for $\rho>0$, because $\alpha\to-\infty$ at the horizons excludes $\alpha\equiv0$. The function $\cG=\sqrt{-\alpha}/\rho$ is superharmonic on $\R^5$ minus the line $q=0$, and it extends continuously to the axis rods, with the values \eqref{eq:axis} or \eqref{eq:axisem}. The cutoff argument of Step 3 is local, so $\cG$ is superharmonic across the axis rods, and it is positive there. In particular,
\begin{equation}\label{eq:nocrit}
U_z(0,z)\ne0\qquad\text{on every axis rod.}
\end{equation}

\emph{Proof of} (A). If $n\ge2$, let $I$ be a bounded axis rod. Since $N\to0$ at the horizons, $U=\ln N\to-\infty$ at both ends of $I$. So $U(0,\cdot)$ has a maximum in $I$, which contradicts \eqref{eq:nocrit}.

\emph{Proof of} (B). For $g\in\Wloc$, $p>3$, the contracted Bianchi identity holds in the sense of distributions (approximate $g$ by smooth metrics). As $T$ has only the orbit components $T^{AB}=\mu u^Au^B$, it reads $u^Au^B\partial_i\gamma_{AB}=0$ for $i\in\{\rho,z\}$, almost everywhere on $\{\mu>0\}$. Writing $u=\Gamma(e_0+v\,e_3)$ with $|v|<1$, we obtain the equation of motion
\begin{equation}\label{eq:force}
(1+v^2)\nabla U=v^2\,\nabla\ln\rho+2v\,B .
\end{equation}
Suppose that a point $(0,z_0)$ of an axis rod belongs to the closed support of $\mu$. Then there are points with $\rho>0$ that tend to $(0,z_0)$ and at which \eqref{eq:force} holds. By Lemma~\ref{lem:weyl}(ii), $U_\rho\to0$ and $B\to0$ along this sequence. The $\rho$-component of \eqref{eq:force} gives $v^2=\rho\bigl[(1+v^2)U_\rho-2vB_\rho\bigr]\to0$. The $z$-component gives $(1+v^2)U_z=2vB_z\to0$. Hence $U_z(0,z_0)=0$, which contradicts \eqref{eq:nocrit}. The poles of the horizon do not belong to $M$.\hfill$\qed$

\section{Remarks}\label{sec:remarks}

\paragraph{Newtonian gravity, and the meaning of $\alpha$.}
Let $U$ be the Newtonian potential, $\Delta_3U=4\pi\mu$, of an isolated body of dust in circular motion with velocity $v$, so that $\nabla U=v^2\nabla\ln\rho$ where $\mu\ne0$. Since $\mu U_z=0$, the equation $\rho^{-1}\ha=\hU^{\,2}$ defines a function $\alpha$ that vanishes on the axis and at infinity, and $\Delta\alpha=-|\nabla U|^2+8\pi\mu v^2$. Our proof applies with $B=0$ and gives the Newtonian theorem as well. Here $\alpha$ has a simple meaning. The field carries $z$-momentum in the $z$-direction with the flux density $(U_z^2-U_\rho^2)/8\pi$. Integrated over the disk of radius $\rho$ about the axis at height $z$, this gives
\[
\frac14\int_0^\rho(U_z^2-U_\rho^2)\,\rho'\,\dd\rho'=-\frac{\alpha(\rho,z)}4 ,
\]
and over the rest of the plane it gives $\alpha/4$. So the field outside each such disk pulls the two sides of the plane together with the force $-\alpha/4\ge0$, and the positivity of $\cG$ on the axis says that this force is at least a constant times $\rho^2$ for small $\rho$. Near a point of the axis with $U_z=0$ the field inside the disk provides only $o(\rho^2)$ to balance it. Stresses in the matter would have to provide the rest, and dust has none. In general relativity the dragging of frames changes these forces, but by \eqref{eq:ineq} it cannot reverse them.

\paragraph{Role of the hypotheses.}
The absence of meridional stress is used for the global coordinates and for \eqref{eq:quad}, the condition $S\ge0$ for \eqref{eq:ineq}, and the regular axis for $\alpha=0$ and \eqref{eq:axis}. No sign of the energy density $\cE$ is used. Condition (b) makes the lapse finite. Without it, wherever the coordinates $(\rho,z)$ exist, $\alpha\to+\infty$ where $g(\eta,\eta)\to0$, as at $\rho=1/k$ in the van Stockum cylinder below, and Step 1 fails. So we have not excluded dust stars that contain closed azimuthal causal curves. Asymptotic flatness enters, once the coordinates exist, only through $\limsup\alpha\le0$ and through equal limits of $U$ at the two ends of the axis. So an \emph{excess} angle at infinity, $\alpha<0$ there, would not make dust stars possible either, as long as these two limits are equal. In the proof that $\alpha\equiv0$ in Section~\ref{sec:charged} we used of the electromagnetic field only that its meridional stress is trace-free and not larger than its hoop stress, together with its behaviour at the axis.

\paragraph{Known dust solutions.}
In van Stockum's cylinder $e^{2\alpha}=e^{-k^2\rho^2}/(1-k^2\rho^2)$, so $\alpha>0$ off the axis, which is impossible in an asymptotically flat spacetime by Step 1. The disk of Neugebauer and Meinel~\cite{NM} is a surface layer. There $U_z$ jumps at the centre of the disk, and Rolle's theorem does not apply. An example in closed form is
\begin{equation}\label{eq:disk}
U=-\frac mR,\qquad w=0,\qquad \alpha=-\frac{m^2\rho^2}{2R^4},\qquad R^2=\rho^2+(|z|+a)^2,\quad a,m>0,
\end{equation}
which consists of two halves of the Curzon--Chazy solution. It is asymptotically flat and empty for $z\ne0$. On $z=0$ it has a surface layer without meridional stress and with positive hoop stress, because $W=\rho$ is smooth while $\alpha_z$ jumps by $4am^2\rho^2/R^6$. If $m<\frac34\sqrt3\,a$, then this layer consists of two counter-rotating streams of dust; disks of this kind were constructed by Bi\v{c}\'ak, Lynden-Bell and Katz~\cite{BLK}. Here $\cG=m/(\sqrt2R^2)$, which is superharmonic on $\R^5$ and positive on the axis, as in our proof, and $U_z$ jumps from $-m/a^2$ to $m/a^2$ at the centre. So Theorem~\ref{thm:main} becomes false if surface layers on the axis are admitted.

Several models of galaxies use exact solutions with rotating dust. By Theorem~\ref{thm:main} each of them must violate one of our hypotheses, and the literature shows which: the model of Balasin and Grumiller~\cite{BG} has singularities on the axis~\cite{CNFS}, and an angular excess at large distances~\cite{FSC}; asymptotically Minkowskian models of the van Stockum--Bonnor class have topological defects on the axis~\cite{Ga}; and the density becomes negative outside a certain surface in the differentially rotating solutions of Galoppo and Wiltshire~\cite{GW}. Galoppo~\cite{Ga} poses two alternatives for such models: to match the dust to an asymptotically flat vacuum, or to conclude that an effective pressure is needed. For regular spacetimes in the sense of Definition~\ref{def:iso} the first alternative is excluded. This says nothing against general relativistic models of real galaxies, whose stars also move in the meridional directions and so provide meridional stress.

\paragraph{Vacuum black holes.}
Lemma~\ref{lem:five} also shortens the last step in~\cite{HKWX1}. Let $M_0\ge0$ be the largest logarithmic angle defect of the axis rods. It is shown there that $\alpha\le M_0$. If $M_0$ were attained on a bounded axis rod, then $\sqrt{M_0-\alpha}/\rho$ would be superharmonic, positive, and equal to $|U_z|/\sqrt2$ on this rod, while $U\to-\infty$ at both of its ends. This is impossible. So the defects on the bounded rods are smaller than $M_0$, hence $M_0=0$ is attained on the unbounded rods, and every bounded rod has a negative defect. No expansion at the axis is needed.

\paragraph{Open questions.}
We do not know whether stationary dust with meridional circulation can form a star. By Theorem~\ref{thm:bh}(B) dust in circular motion around a single black hole must keep away from the axis, but we have not excluded a dust ring of positive volume. Degenerate horizons require the analysis of~\cite{HKWX1,HKWX2} at the punctures, which we have not carried out in the presence of matter.

\section*{Verification and research-system disclosure}

The accompanying standard-library Python script \texttt{verify\_dust.py} checks the algebra exactly. It computes the full Einstein tensor of \eqref{eq:metric} symbolically and verifies \eqref{eq:Wharm} and Lemma~\ref{lem:ids} for arbitrary $U,w,\alpha$; the equation of motion \eqref{eq:force}; the electromagnetic stress \eqref{eq:em}; the algebra of \eqref{eq:ineq}, \eqref{eq:G5} and of the remark after Lemma~\ref{lem:five}; and the Newtonian identities of Section~\ref{sec:remarks}. It also tests the equations, including the axis formulas \eqref{eq:axis} and \eqref{eq:axisem}, in exact arithmetic on the van Stockum, Kerr, Kerr--Newman and extremally charged dust solutions and on the disk \eqref{eq:disk}, and it confirms that deliberately wrong versions of the identities are rejected. The analytic steps, namely the global coordinates, the superharmonicity across the axis, the mean value property and the behaviour at horizons and at infinity, are proved in the text and are not checked by the script. The script is available at \url{https://github.com/Nth-Research-Collective/research/tree/main/projects/rotating-dust-stars}.

The proofs, the script and the text of this paper were produced by Beyond, the AI research system run by Nth Research Collective. No human referee has checked them.


\begin{thebibliography}{99}\small

\bibitem{AB} L.~Ahlfors and L.~Bers, Riemann's mapping theorem for variable metrics, \emph{Ann. of Math.} \textbf{72} (1960), 385--404.

\bibitem{BG} H.~Balasin and D.~Grumiller, Non-Newtonian behavior in weak field general relativity for extended rotating sources, \emph{Int. J. Mod. Phys. D} \textbf{17} (2008), 475--488. arXiv:astro-ph/0602519.

\bibitem{BZ} M.~L.~W.~Basso and V.~T.~Zanchin, Rotating charged fluids: theorems and results for Weyl-type systems, \emph{Phys. Rev. D} \textbf{108} (2023), 084003. arXiv:2308.12818.

\bibitem{BS} R.~Beig and R.~M.~Schoen, On static $n$-body configurations in relativity, \emph{Class. Quantum Grav.} \textbf{26} (2009), 075014. arXiv:0811.1727.

\bibitem{BLK} J.~Bi\v{c}\'ak, D.~Lynden-Bell and J.~Katz, Relativistic disks as sources of static vacuum spacetimes, \emph{Phys. Rev. D} \textbf{47} (1993), 4334--4343.

\bibitem{Bo} W.~B.~Bonnor, A rotating dust cloud in general relativity, \emph{J. Phys. A} \textbf{10} (1977), 1673--1677.

\bibitem{BJK} {\L}.~Bratek, J.~Ja{\l}ocha and M.~Kutschera, Van Stockum--Bonnor spacetimes of rigidly rotating dust, \emph{Phys. Rev. D} \textbf{75} (2007), 107502. arXiv:astro-ph/0603791.

\bibitem{Cap} A.~Caporali, Non-existence of stationary, axially symmetric, asymptotically flat solutions of the Einstein equations for dust, \emph{Phys. Lett. A} \textbf{66} (1978), 5--7.

\bibitem{Ca} B.~Carter, Killing horizons and orthogonally transitive groups in space-time, \emph{J. Math. Phys.} \textbf{10} (1969), 70--81.

\bibitem{Ch} S.-S.~Chern, An elementary proof of the existence of isothermal parameters on a surface, \emph{Proc. Amer. Math. Soc.} \textbf{6} (1955), 771--782.

\bibitem{CNFS} L.~F.~O.~Costa, J.~Nat\'ario, F.~Frutos-Alfaro and M.~Soffel, Reference frames in general relativity and the galactic rotation curves, \emph{Phys. Rev. D} \textbf{108} (2023), 044056. arXiv:2303.17516.

\bibitem{DR} U.~K.~De and A.~K.~Raychaudhuri, Static distribution of charged dust in general relativity, \emph{Proc. R. Soc. Lond. A} \textbf{303} (1968), 97--101.

\bibitem{FSC} M.~Fontana, F.~Scali and S.~L.~Cacciatori, Asymptotically conically Minkowskian spacetimes from self-gravitating dust, preprint (2024). arXiv:2412.13048.

\bibitem{Fr} J.~Frauendiener, Non-existence of stationary, axisymmetric dust solutions of Einstein's equations on spatially compact manifolds, \emph{Phys. Lett. A} \textbf{120} (1987), 119--123.

\bibitem{Ga} M.~Galoppo, Topological constraints on general relativistic galaxy modelling, \emph{Eur. Phys. J. C} \textbf{85} (2025), 382. arXiv:2310.15382.

\bibitem{GW} M.~Galoppo and D.~L.~Wiltshire, Exact solutions for differentially rotating galaxies in general relativity, preprint (2024). arXiv:2406.14157.

\bibitem{Go} \'E.~Gourgoulhon, An introduction to the theory of rotating relativistic stars, lecture notes (2010). arXiv:1003.5015.

\bibitem{Gu} N.~G\"urlebeck, The interior solution of axially symmetric, stationary and rigidly rotating dust configurations, \emph{Gen. Relativ. Gravit.} \textbf{41} (2009), 2687--2696. arXiv:1105.2316.

\bibitem{HKWX1} Q.~Han, M.~Khuri, G.~Weinstein and J.~Xiong, Kerr black hole uniqueness, preprint (2026). arXiv:2608.23325.

\bibitem{HKWX2} Q.~Han, M.~Khuri, G.~Weinstein and J.~Xiong, Electrovacuum black hole uniqueness, preprint (2026). arXiv:2609.11140.

\bibitem{KT} W.~Kundt and M.~Tr\"umper, Orthogonal decomposition of axi-symmetric stationary spacetimes, \emph{Z. Phys.} \textbf{192} (1966), 419--422.

\bibitem{Maj} S.~D.~Majumdar, A class of exact solutions of Einstein's field equations, \emph{Phys. Rev.} \textbf{72} (1947), 390--398.

\bibitem{Mar} M.~Marvan, Matching van Stockum dust to Papapetrou vacuum, \emph{J. Geom. Phys.} \textbf{190} (2023), 104878. arXiv:2207.04740.

\bibitem{NM} G.~Neugebauer and R.~Meinel, General relativistic gravitational field of a rigidly rotating disk of dust: solution in terms of ultraelliptic functions, \emph{Phys. Rev. Lett.} \textbf{75} (1995), 3046--3047. arXiv:gr-qc/0302060.

\bibitem{Pap47} A.~Papapetrou, A static solution of the equations of the gravitational field for an arbitrary charge distribution, \emph{Proc. Roy. Irish Acad. A} \textbf{51} (1947), 191--204.

\bibitem{Pap66} A.~Papapetrou, Champs gravitationnels stationnaires \`a sym\'etrie axiale, \emph{Ann. Inst. H. Poincar\'e A} \textbf{4} (1966), 83--105.

\bibitem{Pf} H.~Pfister, Do rotating dust stars exist in general relativity?, \emph{Class. Quantum Grav.} \textbf{27} (2010), 105016.

\bibitem{Pr} E.~Prywes, The Hodge star operator and the Beltrami equation, preprint (2018). arXiv:1801.08109.

\bibitem{RW} I.~R\'acz and R.~M.~Wald, Global extensions of spacetimes describing asymptotic final states of black holes, \emph{Class. Quantum Grav.} \textbf{13} (1996), 539--553. arXiv:gr-qc/9507055.

\bibitem{SP} U.~M.~Schaudt and H.~Pfister, Isolated Newtonian dust stars are unstable but can be stabilized by exterior matter, \emph{Gen. Relativ. Gravit.} \textbf{33} (2001), 719--737.

\bibitem{vS} W.~J.~van Stockum, The gravitational field of a distribution of particles rotating about an axis of symmetry, \emph{Proc. R. Soc. Edinburgh} \textbf{57} (1938), 135--154.

\bibitem{Wi} J.~Winicour, All stationary axisymmetric rotating dust metrics, \emph{J. Math. Phys.} \textbf{16} (1975), 1806--1808.

\bibitem{ZAT} T.~Zingg, A.~Aste and D.~Trautmann, Just dust: About the (in)applicability of rotating dust solutions as realistic galaxy models, arXiv:astro-ph/0608299 (2006).

\end{thebibliography}
\end{document}